\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1.065in,vmargin=1.00in,headheight=14pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.06,0.22,0.36}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Diffeomorphisms of arbitrary finite smoothness violating Shub's entropy conjecture},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Topological entropy and the action on integral homology}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\htop}{h_{\mathrm{top}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\allowdisplaybreaks[1]
\title{Diffeomorphisms of arbitrary finite smoothness\\violating Shub's entropy conjecture}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} and Peiwei Wu}
\date{December 27, 2026}
\makeatletter
\renewcommand{\@maketitle}{%
 \begin{center}
 {\LARGE\@title\par}\vskip 1em
 {\large\@author\par}\vskip .55em
 \@date
 \end{center}\vskip 1em}
\makeatother
\begin{document}

\let\titlethanks\thanks
\renewcommand{\thanks}[1]{\titlethanks{#1}\kern.45em\relax}
\maketitle
\vspace{-1.1em}

\begin{abstract}
For every integer $r\ge1$ we construct a $C^r$ diffeomorphism violating Shub's entropy conjecture. The manifold and isotopy class are fixed. With $\lambda=(3+\sqrt5)/2$, the entropy is $7\log\lambda$, while the logarithm of the homological spectral radius and the minimum entropy among smooth representatives both equal $8\log\lambda$. Eight factors contribute to homology, but each ergodic measure sees a fixed factor. Two waiting intervals let us predict a future position without erasing any auxiliary coordinate. We compute the derivative growth in both directions and obtain the linear order in $r$ required by Yomdin's theorem.
\end{abstract}

\section{Introduction}

Shub's entropy conjecture \cite{Shub,ICM} asks whether the action of a differentiable self-map $f$ of a closed manifold on real homology forces the lower bound
\[
 \htop(f)\ge\log\rho(f_*),\qquad
 \rho(f_*)=\max_k\rho\big(f_{*,k}:H_k(M;\R)\to H_k(M;\R)\big).
\]
Yomdin's theorem \cite{Yomdin} gives this inequality for $C^\infty$ maps. How many derivatives suffice if $f$ is invertible? We show that no finite number suffices, even when we fix the manifold and the isotopy class.

Write
\[
 A=\begin{pmatrix}2&1\\1&1\end{pmatrix},\quad
 \lambda=\frac{3+\sqrt5}{2},\qquad
 R(f)=\lim_{n\to\infty}\frac1n\log\sup_{x\in M}\|D_x f^n\|.
\]
For diffeomorphisms the limit exists by subadditivity and is independent of the smooth metric by compactness.

\begin{theorem}\label{thm:main}
There exist a finite integer $b\ge24$, a closed connected oriented smooth manifold $M$ of dimension $65+8b$, a smooth orientation-preserving diffeomorphism $F_{\rm ref}$ of $M$, and a constant $c>0$ with the following property. For every integer $r\ge1$ there is an orientation-preserving diffeomorphism $F_r$ with $F_r,F_r^{-1}\in C^r$, isotopic to $F_{\rm ref}$ through $C^r$ diffeomorphisms, such that
\begin{align*}
 (H_{16}(M;\Z),(F_r)_{*,16})&\simeq ((\Z^2)^{\otimes8},A^{\otimes8}),\\
 \htop(F_r)&=7\log\lambda<8\log\lambda
 =\log\rho((F_r)_{*,16})=\log\rho((F_r)_*),\\
 R(F_r)&=R(F_r^{-1})=cr.
\end{align*}
The minimum of $\htop$ among smooth diffeomorphisms smoothly isotopic to $F_{\rm ref}$ is $8\log\lambda$.
\end{theorem}

Only the representative varies with $r$. In particular, taking $r=k+1$ covers every classical $C^{k,\alpha}$ class with $k\ge1$ and $0<\alpha\le1$, including a Lipschitz $k$th derivative. Section~12 gives representatives of exact integer and H\"older regularity by a local change of coordinates. We leave open the infimum of entropy in each finite class. The parameter $b$ counts auxiliary coordinates per factor. Our proof requires some finite $b\ge24$ and does not specify $b=24$.

\subsection{Related results}

Manning's lower bound from first homology \cite{Manning} detects only the identity here. The full bound of Marzantowicz and Przytycki \cite{MP} for continuous maps of nilmanifolds does not apply either. The retraction onto one half of the double in Section~10 gives $\pi_2(M)\ne0$, excluding asphericity. By Liao, Viana and Yang \cite[Theorem~A]{LVY}, our examples necessarily lie in the $C^1$ closure of the diffeomorphisms exhibiting a homoclinic tangency. Shub \cite[Sec.~2]{ICM} discusses the earlier Lipschitz and piecewise linear examples. For a topological construction by thickening and doubling see also Potrie \cite[Appendix~A]{Potrie}.

The noninvertible $C^1$ example of OpenAI \cite[Theorem~1.1 and Sections~2--5]{OAI} has zero entropy and eigenvalue $2$ on second homology. We use its position-dependent clock, overlapping observation windows and idea of discounting a prediction by the amplification it will undergo. Gogolev \cite[Sections~4 and~6]{Gnote} treats every finite order for a noninvertible map on $S^1\times(S^2)^3$. His estimate (6.1) for derivatives of forward iterates is the starting point for our estimate with two histories. Remark~8.3 of that note discusses the prospect of diffeomorphisms. Wang and Wilkinson \cite[p.~2, footnote~1]{WW} described the invertible case as open on December 1, 2026. Their Theorem~1.1 concerns the choice of fitted representatives of powers on simply connected manifolds.

\paragraph{The announcement concerning invertibility.}
In the abstract of his December 4, 2026 talk at the Penn State Dynamics Workshop, Gogolev \cite[p.~2]{Gtalk} described a $C^r$ map for $r\ge1$ and indicated that, if time permitted, he would explain a modification giving an invertible diffeomorphism in dimension $60$. The abstract gives no proof and does not separately specify the regularity of the modification. We cannot say what was presented or circulated privately. As of December 27, 2026, we have been unable to locate a public written proof of that modification. We make no claim of priority.

\section{Why two waits are needed}

There are two obstructions to making the sphere example invertible. First, an automorphism of a free abelian group of finite rank has characteristic polynomial with constant term $\pm1$, so it cannot have eigenvalue $2$. In fact on $S^1\times(S^2)^q$ every cohomology ring automorphism has spectral radius one. If $u_i$ are the integral sphere generators, then
\[
             \left(\sum_i a_i u_i\right)^2
                 =2\sum_{i<j} a_i a_j u_i u_j .
\]
Independence of the products shows that the primitive square-zero classes in degree two are exactly $\pm u_i$. They are permuted up to sign and, together with the circle class, generate the ring. We use a thickening of $S^2\vee S^2$ instead. Its two generators can be mixed by $A$.

Second, the noninvertible construction periodically resets its auxiliary coordinates, which we call registers. An injective update cannot simply discard their old values. Suppose a register must deliver a vector $B$ after $m-1$ multiplications by $L>1$. Adding $L^{1-m}B$ gives the desired contribution. An old error of size $\varepsilon$, however, can then contribute $L^{m-1}\varepsilon$. No fixed accuracy suffices when $m$ is unbounded. We precede the addition by a variable number of contractions. The time spent contracting must control the later amplification. In the other direction, the coefficient $L^{1-m}$ must pay for differentiating the reconstruction of a possibly long past. These requirements lead to the two inequalities in \eqref{eq:6.4}.

\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
Clock reading & Role in a completed turn\\
\midrule
Near $10$ & Each position avoids two small central cylinders.\\
Near $50$ & Positions near a center contract, as do all registers.\\
Near $85$ & Recover the earlier positions and predict the later ones.\\
Near $130$ & Distances near the centers double and registers amplify.\\
Near $167$ & Move one predicted position into a central cylinder.\\
Next approach to $50$ & The trapped position prevents passage.\\
\bottomrule
\end{tabular}
\end{center}

A further difficulty is topological. A continuous prescription of paths from every point of the thickening to one center would contract the thickening. The early observation removes a disk from each projected sphere. Section~5 uses these holes to contract the projected iterate with speed independent of the number of iterates. Its spatial Lipschitz constant may grow exponentially. This distinction lets us encode each path using a fixed number of real parameters.

Each of the three observations uses two cutoffs. We assign a separate position to each of the eight triples of cutoffs. In a completed turn one triple is sampled where all three cutoffs equal one. Its position stops the next turn. The homology records all eight factors simultaneously, whereas an ergodic measure sees at most seven moving positions.

Sections~3--5 build the positions and the motions. Sections~6 and~7 compare the two delays and bound every mixed derivative of the discounted prediction through the prescribed order. In particular the gain enters only after we estimate the two histories. Section~8 determines the entropy of each trapping embedding. Section~9 first realizes the smooth embeddings with the inputs switched off on a common double, then inserts the inputs by translations on the target. Sections~10 and~11 compute the entropy, homological action and derivative growth and give the smooth comparison.

\section{A trapping embedding with two handles}

We construct the same type of domain for each time direction. The embeddings differ in their signed crossing numbers. We use a two-dimensional disk for each sphere generator. The remaining six coordinates separate different sheets over that disk and allow us to reverse the sign of a crossing while preserving the orientation of the whole space. Throughout, a disk is closed unless otherwise indicated, and a cylinder in a handle includes the whole transverse disk. We use the standard collar, approximation and transversality theorems of differential topology \cite{Hirsch}.

\subsection{Geometry and signs}

Take a compact oriented eight-manifold $W$ with boundary. It is an eight-ball with two unlinked, trivially framed two-handles attached. In particular it is parallelizable (it can be made as a regular neighborhood of two disjoint standard two-spheres joined by a straight tube in Euclidean eight-space). It has the homotopy type of $S^2\vee S^2$. Its connected boundary is simply connected, for instance by the dual handle decomposition of the pair with indices 6 and 8.

Use product handles $D^2\times D^6$ with variables $(z,w)$. Call the remaining closed ball part $B$, including the attaching faces $|z|=1$. More precisely, use long collars at the attachments, smooth the outside boundary at the original joins and cut across straight collars. Then $B$ has corners at the edges of the cut faces, and the union has smooth boundary. Here is a useful choice of coordinates on this ball part. In two disjoint standard patches $\xi_i(\theta,w)$ of the unit seven-sphere, extend a smaller round ball by radial collars out to $r=1$ for $|w|\le1$. The outer ends are the cut faces. Take vertical sides $|w|=1$ near the cuts, rounding the roots of the collars away from the cuts. Use the signed coordinate $u=r-1$ on the ball side and $u=1-|z|$ on the handle side. Thus $|w|=1$ is a smooth side across the cut. All of $B$ is contained in the unit ball and contains a round ball about the origin. This is just the ball with attaching collars described above.

We construct embeddings $f_s:W\to\operatorname{int}\,W$, $0\le s\le1$, separately for each of
\[
 P=A,\qquad P=A^{-1}=\begin{pmatrix}1&-1\\-1&2\end{pmatrix}.
\]
Columns index the sources. Use a directed edge from $i$ to $j$ for each of the $|P_{ji}|$ occurrences. In each source disk use the central disk of radius $1/4$ for one positive self-edge, and disks of radius $1/16$ centered at $(1/2,0)$ and, as needed, $(-1/2,0)$ for the other edges. The sign of an edge is the sign of its matrix entry. The transition from the interior of an edge disk to the interior of the target handle has the form
\begin{equation}\label{eq:3.1}
 (z,w)\longmapsto (h_e(z),d_e+\mu Q_e w).
\end{equation}
This formula first describes $f_0$. The central $h_e$ preserves angle and has radius function $c_0$ increasing smoothly from 0 to 1 on $[0,1/4]$. Take
\[
 c_0(r)=r/4+C\int_0^r\eta(u)\,du,
\]
where $\eta$ increases smoothly and monotonically from 0 at $1/16$ to 1 at $1/8$, is constant outside that interval, and $C=(15/16)/\int_0^{1/4}\eta(u)\,du$ gives $c_0(1/4)=1$. Thus $c_0(r)=r/4$ up to $1/16$. There is a unique positive fixed radius $a$, with $1/16<a<1/4$, and $c_0'\ge1$ on $[a,1/4]$ by convexity. The secant slope of $c_0(r)-r$ from $1/16$ to $a$ is positive, so $c_0^\prime(a)>1$. Use the disk centered at $+1/2$ on the real axis for the cross-edge and the one at $-1/2$ for any additional self-edge. The noncentral $h_e$ are similarities onto the unit disk with linear part $16\operatorname{diag}(\epsilon_e,1)$, where $\epsilon_e$ is the sign of the edge.

Choose the orientations of the handle charts compatibly with that of $W$. On the central edge put $Q_e=I$, $d_e=0$. Otherwise take $Q_e=\operatorname{diag}(\epsilon_e,1,\ldots,1)$ and use the first transverse axis for the offset, $+1/2$ for a cross-edge and $-1/2$ for an additional self-edge. The two signs multiply to $+1$. For $0<\mu<1/16$ the incoming transverse disks are disjoint. We choose $\mu$ sufficiently small below.

Here an open edge cylinder means the open base disk times the entire closed transverse disk, relatively open in the handle. Points outside all open edge cylinders go to $B$, and $B$ is mapped strictly into itself with all its orbits converging to one fixed point.

\paragraph{The ball and the core disks.} We first specify the map away from the edge cylinders. Embed $B$ in a small ball of radius $\varepsilon$ in its interior by radial scaling by $\varepsilon$, with the following angular change. Near the cut faces use $\xi_i(\theta,w)\mapsto\xi_i(\theta,\mu w)$, extended to a diffeomorphism of the angular sphere. This is obtained by a radial increasing reparametrization in slightly larger disjoint patches, equal to the identity close to their outer edges. Interpolate from identity deep inside the ball part to this change near the ends by a smooth radial cutoff, using the convex interpolation of the radial reparametrizations. This is an embedding since the new radius is strictly increasing and the sphere maps are diffeomorphisms. Arrange it to be pure scaling on a ball containing the image. Its core face circles and their outward continuations are independent of $\mu$.

For each handle, first embed its core. On the small disks prescribe $(h_e(z),d_e)$, continuing a little beyond each disk through the target attaching collar into $B$. Use the signed coordinate $1-|h_e|$ across each target cut. On the outer source collar the continuation at $w=0$ is $\varepsilon(1+u)\xi_i(\theta,0)$. Connect these collars by the remainder of the planar core surface in the open region of $B$ outside the sphere of radius $\varepsilon$. This region is simply connected, being a spherical shell with collars. The boundary loops admit extensions over the planar surfaces by contracting the loops and connecting the resulting constants. Smooth relative to smaller collars. General position relative to the prescribed pieces gives disjoint embedded surfaces since $2+2<8$ and the rank-deficient first jets have codimension 7. The prescribed collars are already disjoint. The fillings can stay in the open region, using the side of each boundary circle specified by its collar.

\paragraph{Thickening the cores.} We need six transverse vectors agreeing with the prescribed differentials. On an entire source core disk choose a reference positive completion of the two differential columns to a frame, possible over a disk. On each edge disk the required completion from \eqref{eq:3.1} extends over the disk, so on its boundary the relative loop is zero in $\pi_1\mathrm{GL}^+(8)$. On the outer circle the prescribed full differential is that of the ball embedding in the global trivialization, along a loop bounding in $B$, and hence is also null. The change from the source product frame to the global frame extends over the source core disk, so this factor of the comparison loop is null as well. The space of positive completions of two fixed independent columns retracts to $\mathrm{SO}(6)$, and $\pi_1 \mathrm{SO}(6)\to\pi_1 \mathrm{SO}(8)$ is an isomorphism by the successive sphere fibrations. Thus the prescribed completions, with the common positive scale $\mu$ removed from the last six columns, extend relative to the collars. Indeed, contract the comparison loops separately and join the resulting constants over the planar region. Smooth relative to the prescribed collars. The outer collar model in the rescaled transverse variable $v=\mu w$ is $\varepsilon r\,\xi_i(\theta,v)$ and is independent of $\mu$.

Use tubular coordinates with these transverse vectors, agreeing on smaller collars with the prescribed product formulas. Explicitly one can interpolate in local exponential coordinates between the first-order tubular map and the prescribed maps where their first jets on the core agree. The discrepancy is $O(|v|^2)$ with derivative $O(|v|)$ there. A fixed cutoff in the core variables thus preserves the full rank for small $|v|$. Compactness of the embedded cores gives a common positive tube radius, by local injectivity and separation away from the diagonal. A sequence of collisions at thickness tending to zero would limit to a single core point and violate local injectivity there. Choose $\mu$ smaller than this radius. The outer continuations have radius strictly greater than $\varepsilon$ off their seam. The inner continuations stay in $B$ on the nonedge side. Compact pieces away from the seams have positive separation from the forbidden boundaries. This proves injectivity, smooth matching, and exactly the asserted transitions, including at the boundaries of the disks. On each edge the absolute determinant in these coordinates is $\mu^6|\det Dh_e|>0$. Elsewhere it is nonzero by the embedding construction.

\paragraph{The quotient.}
Collapsing $B$ and forgetting $w$ on the handles gives a Lipschitz continuous quotient map
\[
 q:W\to Y=D^2/\partial D^2\,\vee\,D^2/\partial D^2
\]
with the quotient length metric. Within one disk the distance is the minimum of the chord length and the sum of the distances to the rim. Between disks it is the distance through the common point. Projection has bounded speed in each handle and is constant on $B$, which also gives the Lipschitz estimate across a cut. The map $q$ is a homotopy equivalence by the handle description, or by the isomorphism on cellular homology and simple connectivity. The cellular generators can be represented by each core capped off in $B$. Their images under $q$ are the two degree-one quotient disks. The induced map $g$ on $Y$ uses the $h_e$ on edge disks and sends the rest to the wedge point. It is Lipschitz by the branch bounds and the constant values on the rims. In particular $q f_0=g q$. Each edge contributes its signed degree once, giving $P$ on $H_2(W;\mathbb Z)$.

\subsection{A change confined to the central branches}

Write $p_i=(0,0)$ in handle $i$. Precompose $f_0$ there with a diffeomorphism
\[
             (z,w)\mapsto(\chi_s(z),\ \omega_{s\zeta(z)}(w)).
\]
The radial $\chi_s$ is the time $s$ flow of $(\log 8)z$ cut off smoothly to zero by radius $1/32$. The radial $\omega_s$ uses $(\log(2/\mu))w$ cut off by radius $1/2$. Choose both vector fields equal to the indicated linear fields on smaller neighborhoods of zero. Take $0\le\zeta\le1$ equal to 1 near zero and supported in $|z|<1/32$. Use identity elsewhere. These are triangular diffeomorphisms with smooth inverses by first recovering the old $z$ with $\chi_{-s}$ and then reversing the transverse flow at that $z$. They preserve all edge cylinders and give the family $f_s$. On sufficiently small neighborhoods the whole unit-time trajectories stay in the linear regions. The multipliers after composition are $8/4=2$ and $\mu(2/\mu)=2$. Thus $f_1$ is exactly dilation by 2 close to each $p_i$, while $f_0$ there is $(z/4,\mu w)$. Each $p_i$ is fixed with no other preimage. In fact $f_s(W)=f_0(W)$ for every $s$ since the change is by precomposition.

All products of steps $f_s$ have a useful projection property. Until a step starts in $|z|<1/32$, the projected orbit agrees with the $g$-orbit. After such a step both projections remain in the same small central disk since $\chi_s$ preserves that disk and $c_0$ contracts it. Consequently for any $N$ and any parameters,
\begin{equation}\label{eq:3.2}
 \begin{gathered}q(f_{s_N}\cdots f_{s_1}x)=g^N q(x)\\
 \text{or } q(f_{s_N}\cdots f_{s_1}x)\text{ and }g^N q(x)\text{ lie in the same disk }|z|\le1/32.\end{gathered}
\end{equation}
On a fixed compact Riemannian model all these embeddings have bounded derivative and a uniformly positive smallest singular value by continuity and compactness, including the seams.

\section{Entropy of a single position}

\begin{lemma}\label{lem:one}
For $s=0,1$ we have $\htop(f_s)=\log\lambda$.
\end{lemma}
\begin{proof}
We first locate the recurrent points. In $B$ only the attracting fixed point is recurrent. Each closed central cylinder $|z|\le a$ is forward invariant. There the radii of $z$ follow a nondecreasing map and the angle stays fixed. At a recurrent point the radius is fixed, since a strict change gives a monotone orbit bounded away from its starting value after one step. Hence the $w$ radius also follows a single nondecreasing map, with constant direction, and recurrence forces a fixed point. The same reasoning covers the two origins. A recurrent point which ever enters one of these closed sets lies in it.

On the remaining recurrent orbits the branch word of length $n$ is a graph path. The inverse branches on the allowed $z$ coordinates are 1-Lipschitz. For the central one, the inverse radius function has Lipschitz constant at most one and does not increase the radius on $[a,1]$. The squared distance formula $(r-r')^2+2rr'(1-\cos\theta)$ gives the assertion even across the missing inner disk. The other inverse branches have ratio $1/16$. The forward stable coordinates on a common word contract by $\mu$ at every step. Thus for a given word one needs just fixed finite meshes for $z_n$ and $w_0$ to control the whole orbit to any given accuracy. The number of sets needed at scale $\epsilon$ is bounded by
\begin{equation}\label{eq:4.1}
 C_\epsilon\,\mathbf{1}^{T}|P|^n\mathbf{1}
                \le 2 C_\epsilon\lambda^n,
\end{equation}
since the two unsigned matrices are interchanged by swapping the two vertices and are symmetric with operator norm $\lambda$. Equivalently apply this covering estimate on the compact set of paths staying in the closed edge cylinders with $|z|\ge a$ forever. A point on an outer edge boundary goes to $B$ and cannot create a new recurrent path.

For an explicit choice of mesh, let $L_0\ge1$ bound the forward Lipschitz constants of the two handle charts from Euclidean product coordinates into the Riemannian manifold. Subdivide each coordinate of $[-1,1]^2$ and $[-1,1]^6$ into $\lceil 8L_0/\epsilon\rceil+1$ parts. For points sharing both cells and the word, the above estimates give distance at every sampled time strictly below $\epsilon$. Thus one can take $C_\epsilon=(\lceil8L_0/\epsilon\rceil+1)^8$.

Every invariant probability gives full measure to the recurrent points. They lie in the union of the compact survivor set above and the fixed point set. Both sets are forward invariant. Each ergodic probability therefore gives full measure to one of them. The variational principle \cite{Walters} and \eqref{eq:4.1} give the upper bound.

For the reverse inequality, let $\mathcal N_{n}=\mathbf{1}^T|P|^n\mathbf{1}$ count the labelled words, taking entrywise absolute values \emph{before} the power. The characteristic equation gives
\[
 \mathcal N_{0}=2,\qquad \mathcal N_{1}=5,\qquad \mathcal N_{n+2}=3\mathcal N_{n+1}-\mathcal N_{n} .
\]
The coefficient of $\lambda^n$ is $(5-2\lambda^{-1})/(\lambda-\lambda^{-1})>0$. Realize each word by choosing a terminal base point $z_n$ of radius $a$ in its last handle and pulling back the base coordinates alone. Each inverse radius is at least $a$ and less than one. Set $w_0=0$ and propagate the transverse coordinates forward. These orbits use the same branches for $s=0,1$. Distinct words visit distinct closed edge cylinders at some time before $n$. The finite family of disjoint compact cylinders has a positive minimum separation. Hence at one fixed scale there are $\mathcal N_{n}$ separated points, proving the lower bound.
\end{proof}

\section{Moving a predicted point by a bounded family of paths}

To move the predicted point we need a continuous family of paths of uniformly bounded length. Applying $f_0^N$ to a fixed family of paths gives no such bound. \emph{At most exponential} below means $\le C^{N+1}$ for a fixed finite $C>1$. A positive scale is called exponentially bounded below if it is $\ge C^{-N-1}$. Products of finitely many such bounds and sums of exponentially many such upper bounds still have this form, with increased $C$.

Put $r_1=1/128$, $r_2=1/64$ and
\[
 U=W\setminus\bigcup_i\{(z,w)_i: |z|<r_1\}.
\]
Let $K_0\subset\operatorname{int}\,W$ be compact and contain all $f_s(W)$, which is possible by compactness. Fix a smooth Euclidean embedding of $W$. Call $(x,y)$ admissible at length $N\ge1$ if $x\in U$ and $y=f_{s_N}\cdots f_{s_1}x$ for some $s_i\in[0,1]$. These pairs form a compact set. The positive length places the endpoint in $K_0$, away from the boundary where our motions must be trivial.

\begin{lemma}[Motion]\label{lem:motion}
There exist a finite integer $b\ge24$, a smooth family $D_v$ of diffeomorphisms of $W$, $v\in\R^b$, supported in a common compact subset of the interior, with $D_0=\mathrm{id}$, and coefficients $a_N$ on admissible pairs such that
\[
 |a_N|\le 1/128,\qquad \operatorname{Lip}(a_N)\le C^{N+1},
 \qquad D_{a_N(x,y)}(y)=p_1.
\]
There is a common $0<\tau<1/32$ such that $|v-a_N(x,y)|\le2\tau$ sends $y$ by $D_v$ into $|z|<r_1/2$ in the first handle.
\end{lemma}

We prove the lemma in two steps. First we contract the projected iterate. We then lift the resulting paths and realize a fixed number of samples by flows on $W$.

\subsection{Contracting the projected map}

We first give homotopies of $g^N$ on $q(U)$ to the wedge point with Lipschitz constant in the homotopy parameter bounded independently of $N$, and spatial Lipschitz constant at most exponential. The initial map is spatially at most exponentially Lipschitz since $g$ is Lipschitz. The domain consists of two annuli $r_1\le r\le1$ with the two outer circles collapsed to the common point. Work separately in each annulus.

For every path of length $N\ge1$ out of this handle the corresponding inverse composition $\psi$ maps a whole closed unit disk into the initial disk. On its image the iterate is $\psi^{-1}$ in the final sphere, modulo the boundary. Elsewhere the iterate is the wedge point. This follows inductively from the edge rule, with boundaries going to the wedge point. The disks are disjoint. There are at most $3^N$. Choose $K_{\rm br}\ge 2$ bounding the first and second derivatives of all one-step direct and inverse branches in disk coordinates, enlarged to bound their Lipschitz constants. The one-step domains are convex. We apply the bounds one step at a time, without assuming convexity of an iterated disk. Each $\psi$ is bi-Lipschitz with constants $K_{\rm br}^{\pm N}$ by successive application, and the second derivatives of the compositions in either direction on their branch domains are at most exponential by the chain rule (for example the recurrence $b_{j+1}\le K_{\rm br} b_j+K_{\rm br}^{2j+1}$ suffices).

The point $\psi(0)$ has distance at least $K_{\rm br}^{-N}$ from the boundary of its disk. Apart from the all-central path these centers have initial radius greater than $a$. Indeed the first noncentral disk is outside $a$, and any preceding central inverse preserves the strict inequality. The all-central center is zero. Hence the noncentral centers are separated from each other and from the annular ends at least exponentially. Their radii are at most $9/16$. Here and in what follows distances between angular variables are taken modulo $2\pi$.

\paragraph{Separating the centers.}
The similarities and their inverses preserve the real axis, including on reflected edges. Every center therefore lies on that axis. In the coordinates $(r,\theta+r)$ two nonzero centers on the same ray have angular separation equal to their radial separation, at least $K_{\rm br}^{-N}$ by the rim bound and disjointness. For opposite rays the angular separation is at least $\pi-1$. This one coordinate change works for every length. It and its inverse have bounded derivatives through order two in local angle charts on the annulus.

\paragraph{Concentrating and rounding the disks.}
In the target of $g^N$ deform the radius $r$ linearly to $\min(1,r/\epsilon_N)$, leaving angle fixed, for $\epsilon_N=C_2^{-N-1}$. This homotopy has speed at most 1. Choose $C_2$ large so the surviving supports around the centers have radii $\le K_{\rm br}^N\epsilon_N$ in disk coordinates much smaller than all the preceding separations, and the central one misses the annulus. We detail how small the other supports need be to handle distortion.

Write $u$ for centered coordinates in the slanted polar chart and $H(u)$ for the direct composition near a noncentral center. In balls of some exponentially bounded below radius the map is defined and $H(0)=0$, $D H(0)=M$, $\|M^{-1}\|,\|D^2H\|\le C_3^{N+1}$ with $C_3$ independent of the center. Choose a common radius $R$ less than a tenth of the separations, chart radii and distances to branch boundaries, so that $\|D^2H\|R\le 1/(4\|M^{-1}\|)$ for all centers. It can be chosen exponentially bounded below, by the bounds just proved. Now take $C_2$ so large that all supports fit inside $R/4$ and $\epsilon_N< R/(8\|M^{-1}\|)$ for every center. The choices of $K_{\rm br},C_3,R$ do not depend on $C_2$.

The compressed disk map on $|u|\le R$ is represented by the vector $H(u)/\epsilon_N$ radially clipped at length one, with the unit circle identified to the wedge point. Write $M=QS$ with $Q$ orthogonal and $S$ positive definite. Deform this clipped vector to the clipped vector for $4Qu/R$ as follows, keeping the outer circle based. Interpolate the two lengths linearly, and interpolate the two unit directions by normalizing their convex combination. The inner product of the directions is positive for $u\ne0$, since
\[
 \langle H(u),Qu\rangle\ge |u|^2/\|M^{-1}\|-\tfrac12\|D^2H\||u|^3\ge\frac{7|u|^2}{8\|M^{-1}\|}>0.
\]
The normalizing denominator is at least $1/\sqrt2$. At zero set the vector equal to zero. Near the outer circle both lengths are one and the quotient is constant. Time Lipschitz constants are absolute. Spatial derivatives of the directions are bounded by $C_4^{N+1}/|u|$, which is compensated by the interpolated length $\le C_5^{N+1}|u|$. Thus the maps are Lipschitz also across the center. This step replaces a possibly very eccentric disk by a round one without speeding up the motion.

\paragraph{Contracting along disjoint strips.}
Finally each center has its own strip $|u_2|\le R/2$ running the length of the annulus, where $u_1=r-r_{\rm center}$ and $u_2$ is the slanted angle displacement. Write $\operatorname{clip}(x,-1,1)=\max(-1,\min(1,x))$. In the clipped round model use the arguments
\[
 \left((1-s)\operatorname{clip}(4u_1/R,-1,1)+s,\ 4u_2/R\right),
       \qquad 0\le s\le1,
\]
followed by $Q$, radial clipping and the quotient. At $s=0$ this is exactly the previous map in the quotient. At the outer end the first entry stays 1. At the strip sides the second entry has modulus 2. The inner end is free because no initial point of radius below $r_1$ is in the domain of this homotopy. This is precisely where it would fail on a complete source sphere. At $s=1$ the map is constant in the quotient. The time speed is at most 2 and the spatial bound is $O(1/R)$. All strips operate simultaneously. Gluing is Lipschitz by the length metric and the constant boundary values, including at the collapsed outer circles. A chord through a missing inner disk can be replaced on the missing portion by the shorter boundary arc at cost at most $\pi/2$ times its length. For a shortcut through the collapsed outer rim, use the two radial segments. Thus the spatial estimates hold for the restricted quotient metric as well.

\subsection{From paths to a fixed family of diffeomorphisms}

Fix a Lipschitz homotopy inverse $j:Y\to\operatorname{int}\,W$ to $q$, with a fixed Lipschitz homotopy on $K_0$ in the interior from $y$ to $j q(y)$. Here we can take a collar push of $W$ into its interior first. For clarity, the quotient disk with its length metric admits a Lipschitz degree-one map to the round sphere by sending radius to colatitude $\pi r$. The angular derivative has norm $\sin(\pi r)\le\pi r$, and the map is constant on the rim. Compose with smooth based sphere representatives of the two generators in the interior to obtain $j$. The resulting $j q$ and the inclusion induce the same two based sphere classes in $W$ by Hurewicz, so are homotopic. A Lipschitz homotopy with those endpoints is obtained by uniformly approximating a continuous homotopy on the compact pushed-in model in ambient space, retracting in a tube, and attaching the short straight interpolations followed by retraction at the ends. More precisely, do this on all of $W$ from a collar push to $j q$ and first join $y$ to the push on $K_0$. All paths stay in a fixed compact part of the interior.

Use a fixed Lipschitz radial map on $Y$ collapsing $|z|\le1/32$ to zero in each disk and fixing the outer circle, homotopic to the identity by radial interpolation. Apply this deformation to $q(y)$ and undo it on $g^N q(x)$. The join agrees by \eqref{eq:3.2}. Continue by Section~5.1, all under $j$, and then by a fixed path from the image of the wedge point to $p_1$. We have paths from $y$ to $p_1$ on the compact set of admissible pairs. Their time Lipschitz constant is fixed and their Lipschitz constants in the pair are at most exponential. The quotient estimates on the annuli give the same bounds with ambient distances on $U$, since the annuli have fixed positive inner radius and paths across a collapsed boundary can be estimated through that boundary. All fixed compact smooth domains here admit ambient Lipschitz comparisons using finitely many charts and separation away from the diagonal.

In the fixed Euclidean embedding we implement short motions as follows. On a compact neighborhood of these paths choose finitely many smooth vector fields spanning the tangent spaces, supported in the interior. For instance project the ambient coordinate fields tangentially and apply a cutoff. The time-one flow of their linear combination with coefficients $a$ is a diffeomorphism $T_a$ with inverse $T_{-a}$. For close $u,u'$ in the compact region there is a smooth small choice $a(u,u')$ with $T_a u=u'$. Indeed restrict the differential in $a$ at zero to the orthogonal complement of its kernel using the smooth right inverse $L^*(LL^*)^{-1}$ of the evaluation $L$. Use the inverse function theorem in this rank-eight bundle about the zero section. Compactness gives a uniform radius and bounded derivatives on a smaller neighborhood.

Divide each path into the same finite number of equally spaced intervals so consecutive samples are within that neighborhood. Concatenate the flows, storing their coefficients in one vector scaled down by a fixed constant to norm $\le1/128$. Let $D_v$ undo the scale and apply these flows. It is smooth in $(v,y)$ and is identity off a fixed interior compact set. On the compact control ball $|v|\le1$ both differential norms and inverse differential norms in $y$ are finite, also directly by the flow bound $\exp(\sum_i\|DX_i\|_\infty |a_i|)$ for fields $X_i$ and a product over the fixed intervals. Derivatives in the parameters are bounded by the corresponding variational equations.

Write $a_N(x,y)$ for the scaled list of coefficients. Its Lipschitz constant is at most exponential since the number of samples is fixed. The list depends only on the pair, even when several parameter sequences give the same endpoint. The flows send $y$ exactly to $p_1$. Uniform continuity on the compact control ball gives the tolerance $2\tau$ in the lemma. Take the maximum of $24$ and the two parameter dimensions, padding by ignored coordinates, and the smaller tolerance for both signs. This proves Lemma~\ref{lem:motion}. \hfill$\square$

\subsection{Smoothing the coefficients at a prescribed scale}

For any fixed $N$ the admissible pairs form a compact set, the continuous image of $U\times[0,1]^N$. We need derivatives in the full ambient space of pairs, even at arguments which do not represent an orbit. Extend each component of $a_N$ by the real Lipschitz infimum formula and project onto the closed ball of radius $1/128$. This gives a map $a_N^e$ with the same values on admissible pairs. Projection is nonexpanding. Choose $B_*>1$ absorbing the factor $\sqrt b$ from combining components, so that $\operatorname{Lip}(a_N^e)\le B_*^{N+1}$ for either sign.

In ambient dimension $p$ take a nonnegative smooth kernel $\varphi$ of mass one supported in the unit ball. Put
\[
 d_N=\tau B_*^{-(N+1)},\qquad \varphi_d(u)=d^{-p}\varphi(u/d),
 \qquad B_N=a_N^e*\varphi_{d_N}.
\]
Convexity preserves the norm bound, and $B_*^{N+1}d_N=\tau$. Differentiating only the kernel gives, for $j\ge1$,
\begin{equation}\label{smooth}
\begin{aligned}
 \|B_N\|_\infty&\le1/128,\qquad \|B_N-a_N^e\|_\infty\le\tau,\\
 \|D^j B_N\|_\infty&\le \tfrac1{128}\|D^j\varphi\|_1\tau^{-j}B_*^{j(N+1)} .
\end{aligned}
\end{equation}
The same convolution works across all branch boundaries. The prefactor may depend on $j$, but the base $B_*$ and the coefficients $B_N$ are independent of the desired order.

\section{Comparing the two waiting times}

Use eight copies of $W$, indexed by triples $\ell=(i,j,k)\in\{0,1\}^3$, with the same $P$ throughout a given block. Write $X=(x_\ell)_\ell$. There is a single clock of circumference 200. Until a read acts, the base step, also used for prediction, is
\begin{equation}\label{eq:6.1}
 \begin{aligned}G(t,X)&=(t^\prime,X^\prime),\\
 t'&=t+1-b_1(t)(1-e_1(X))-b_2(t)(1-e_2(X)),\\
 x'_\ell&=f_{s(t')}(x_\ell).\end{aligned}
\end{equation}
Use real lifts first. Take smooth periodic bumps $0\le b_i\le1$ centered at $t_1=50,t_2=130$, vanishing at distances at least 10 and attaining 1 just at their centers, with $|b_i'|\le1/2$. For example use $\exp(-u^2/(1-u^2))$ on $|u|<1$, zero outside, with $u=(t-t_i)/10$. Its absolute derivative in $t$ is at most $2e\,v^2 e^{-v}/10$ for $v=1/(1-u^2)\ge1$, hence at most $8/(10e)$. Choose a smooth periodic function $s$ equal to $1$ on $[118,142]$, supported in $(112,148)$ and valued in $[0,1]$.

Take $e_1$ to be the product over the eight positions of smooth functions which are 0 at $|z|\le r_1$ in either handle, 1 at $|z|\ge r_2$ and on $B$, and strictly between on the transition.

For the second wait choose disjoint tiny Euclidean coordinate balls of radius $\delta<r_1$ about the $p_i$ on which $f_1$ is exact dilation by 2, also on their closures. Write
\[
 d(x)=\min\{1,\sqrt{|z|^2+|w|^2}/\delta\}
\]
in these balls, and 1 outside. Take $e_2$ to be the product of smooth cutoffs of $d(x_\ell)^2$, zero only at 0, equal to 1 at and above 1, between 0 and 1 elsewhere, flat at 1. In particular the cutoff is smooth across the cap and is $O(d^2)$ at the center. Choose an integer $D\ge10$ so for every $s$ and $\ell$
\begin{equation}\label{eq:6.2}
 2^{-D} d(x)\le d(f_s x)\le2^D d(x),\qquad e_2(X)\le 2^D d(x_\ell).
\end{equation}
These follow near the fixed points by nonsingularity and uniform Taylor bounds, and away from them by compactness and uniqueness of preimages. Moreover
\begin{equation}\label{eq:6.3}
 d(f_1 x)=\min(1,2d(x)).
\end{equation}
Indeed the image of the small ball contains that ball, so by injectivity no outside point can enter.

At fixed $X$ the first update has derivative between $1/2$ and $3/2$ in $t$ and is a bijection of the lifted line commuting with deck translation. The next update at fixed $t'$ is a product of embeddings. This order is essential to invertibility.

Use the three windows $(8,12),(83,87),(165,169)$ called early, preparation and read. Unit speed holds in and on both sides of each. After a deck translation, a \emph{complete passage} starts at a sample in $[0,1)$ and ends at the first sample at or above $200$. Select any sampled times in these windows, and write $n$ for steps from early to preparation and $m$ for steps from preparation to read. We allow arbitrary changes to the positions just before updates in the read window. The clock has unit speed throughout that window, independently of the positions.

\begin{lemma}[Comparison]\label{lem:comparison}
In a complete passage every early sample lies in $U^8$ in the position coordinates and has $d(x_\ell)=1$ for every $\ell$. With $J=200D$ the sample counts satisfy
\begin{equation}\label{eq:6.4}
 n\le J(m+1),\qquad m\le J(n+1).
\end{equation}
\end{lemma}
\begin{proof}
If any position has $|z|\le r_2$ at an early sample, the next step puts the factor at $|z|\le r_1$ and it remains there through the first wait. The clock with $e_1=0$ cannot pass through 50 from below because its increasing update fixes 50. This contradicts completion. The same observation applies even if a sample lands exactly at 50 with a trapped coordinate.

For the upper bound on $m$, the first sample at or above 120 occurs within 40 steps after preparation. At it all distances are at least $2^{-D(n+40)}$. While in $[120,140]$ every update uses $f_1$, so after at most $D(n+40)$ steps still in that interval all distances are 1 and remain 1 there. The speed is then one. The remaining crossing costs at most 21 steps and the final unit stretch at most 30 more. Thus $m\le D(n+40)+100$.

For the reverse bound suppose $n>100$. Before the first sample with speed less than 1 all increments have been 1. This first loss occurs at a time in $(40,60)$ within 55 steps of the early sample. At least one position then has $|z|<r_2$. It contracts in both coordinates by at least a factor 4 per step until preparation. Increase $D$ if needed so $2^D\ge 4/\delta$. If the first loss occurred $h\le55$ steps after the early sample, its distance at preparation is bounded by
\[
       \delta^{-1}\sqrt{1+r_2^2}\,4^{-(n-h)}\le2^{D-n+55}.
\]
From preparation up to the first crossing of $131$, at most $m$ steps later, the same distance is bounded above by $2^{D(m+1)-n+55}$. In particular the speed contribution from $e_2$ there is bounded by
\[
                         E=2^{D(m+2)-n+55}.
\]
For $u=(t-130)_+$, from preparation through the first sample at or above 131, $u'\le(3/2)u+E$, since the update with $e_2=0$ fixes 130 and has derivative at most $3/2$. Starting with $u=0$, reaching $u\ge1$ requires $1\le 2((3/2)^m-1)E\le2^{m+1}E$. This gives $n\le (D+1)m+2D+56$, and the claimed coarser comparison follows in both cases. No orbit can start a completed second wait at a fixed point of the dilation. Its distance at the early sample and \eqref{eq:6.2} preclude this.
\end{proof}

The bound on $n$ controls the cost of reconstructing the past. The bound on $m$ prevents amplification from exposing arbitrary old register contents.

\paragraph{Why a uniform time cutoff would fail.}
For either matrix, choose each cross-edge disk at $+1/2$ on the real axis, with real-axis sign $\epsilon=1$ for $A$ and $-1$ for $A^{-1}$. Use arrival offset $+1/2$ in the first transverse coordinate and the same sign there, assigning the opposite offset to any additional noncentral arrival. Start all eight positions on the alternating path of 50 cross-edges with
\[
 z_{50}=0,\quad z_i=\tfrac12+\epsilon z_{i+1}/16\quad(0\le i<50),
 \qquad w_0=0
\]
in these axes. Then $7/16<z_i<9/16$ for $i<50$ and $7/16<w_{50}<9/16$. Starting the clock at $0<\xi<1/2$ gives unit increments up to $50+\xi$. Only then does $e_1$ vanish. The clock takes arbitrarily many steps to leave a neighborhood of $50$ as $\xi\downarrow0$, by continuity at the fixed clock for $e_1=0$. It does leave for each $\xi>0$, since the unassisted increment is strictly positive above $50$ until the next wait.

The projection is now zero, but the transverse coordinate is still nonzero. Injectivity keeps each position distinct from the centers. Equation~\eqref{eq:6.3} therefore ensures passage through the second wait in finite time. By \eqref{eq:6.4} both counts tend to infinity. This example also explains why the distance used for the second wait involves all eight coordinates of a position.

\section{Prediction and the trapping embedding}

For each window take two smooth functions taking values in $[0,1]$, each supported in a subinterval of length less than one. In each window center the functions at offsets $\pm1/4$ from $10,85,167$, respectively. Use support radii $0.4$ and plateau radii $0.26$. The plateau intervals relative to the center are $[-0.51,0.01]$ and $[-0.01,0.51]$. Their unit plateaus cover the interval from center minus $1/2$ to center plus $1/2$. Denote the single-period functions by $\alpha_i,\beta_j,\gamma_k$ respectively. Every complete passage contains a sample on some plateau in every window. \emph{Each individual function} can be sampled with positive value at most once per passage. There is no need to choose a plateau continuously.

\subsection{Prediction with two time indices}

Each term of the prediction must be smooth even at data with no genuine past of the requested length. Work in the ambient Euclidean space of $W$. Extend $(t',x)\mapsto f_{s(t')}(x)$ smoothly across the boundary and in normal coordinates, patch with a partition of unity and cut off in position. For the inverse position map do the same on the compact image of $(t',x)\mapsto(t',f_{s(t')}x)$ modulo the period. Local inverses exist up to and across the boundary by the inverse function theorem. Extend the tests $e_i$ in $[0,1]$ by the same radial formulas in slightly extended handles and balls, projecting first in a tube and smoothly blending with 1 outside. Use the extensions factor by factor. All position functions are bounded, smooth and periodic in the clock with bounded derivatives of each order.

Write $G$ also for the extended forward step. For the auxiliary backward step $G_-$, first apply the extended inverse position maps at the current clock $t'$. At those recovered positions solve the clock equation in \eqref{eq:6.1} for the old $t$. Its derivative in the unknown is at least $1/2$. The solution commutes with translation by 200, drops the clock by an amount in $[0,1]$, and drops it by exactly one near the early window. It is smooth with bounded derivatives of every positive order by the implicit function theorem and compactness of the recovered range modulo the period. Both $G$ and $G_-$ have these derivative bounds. Neither contains the register gain. On the true image $G_-G=\mathrm{id}$.

Put $(T_m,Y_m)=G^m(t,X)$ and $(S_n,Z_n)=G_-^n(t,X)$ on the lift.
For a gain $L>1$ define
\begin{equation}\label{prediction}
 U_\ell(t,X)=\beta_j(t)
 \sum_{\substack{n,m\ge1\\n\le J(m+1),\ m\le J(n+1)}}
 L^{1-m}\alpha_i(S_n)\gamma_k(T_m)
 B_{n+m}\big((Z_n)_\ell,(Y_m)_\ell\big).
\end{equation}
Use the single lifted windows here and periodize the whole input after defining it on one period. Both clock sequences are monotone and have unit steps around their respective tests. Thus for each $\ell$ at most one pair has nonzero weight at any datum, even if the backward steps eventually leave the true history. The norm of each input is $\le1/128$.

\subsection{Mixed derivatives and summation over the delays}

Pointwise uniqueness of the active term leaves open the behavior at limits of longer and longer passages. We estimate the sum of the norms of the derivatives. In particular we never differentiate a hitting time.

\newpage
\begin{lemma}\label{jets}
Fix a channel $\ell=(i,j_0,k)$. Write $Q_{nm}$ for the summand of \eqref{prediction} including $\beta_{j_0}(t)$ and omitting $L^{1-m}$. There exists $H_*>1$ independent of the derivative order, channel and sign such that
\begin{equation}\label{bound}
 \|D^jQ_{nm}\|_\infty\le C_j H_*^{j(n+m+1)}\qquad (j\ge0).
\end{equation}
These are full ambient derivatives in the clock and all eight positions.
\end{lemma}
\begin{proof}
Take $R_0>1$ larger than the first derivative norms of $G,G_-$ for both signs. For either step $g$ we claim
\[
 A_j(q):=\|D^jg^q\|_\infty\le M_jR_0^{jq}\qquad(j\ge1,\ q\ge0).
\]
Take $M_1=1$. At order $j\ge2$ the chain rule for $g\circ g^q$ has one term for each partition $\pi$ of the $j$ labelled directions. The term with one block costs at most $R_0A_j(q)$. In every other term the orders of the inner derivatives are strictly below $j$ and sum to $j$. Induction in the order gives
\[
 A_j(q+1)\le R_0 A_j(q)+E_j R_0^{jq},\qquad
 E_j=\sum_{\pi:\,|\pi|\ge2}\|D^{|\pi|}g\|_\infty
                     \prod_{I\in\pi} M_{|I|}.
\]
Since $A_j(0)=0$, taking $M_j\ge E_j/(R_0^j-R_0)$ proves the claim by induction in $q$. Use common constants for the four maps.

Set $N=n+m$ and $a=((Z_n)_\ell,(Y_m)_\ell)$. At order two the terms for $B_N\circ a$ are $D^2B_N[Da,Da]$ and $DB_N D^2a$. Both components of $a$ can depend on every variable. In general an inner block of size $d$ costs at most $2M_dR_0^{dN}$. With $p$ blocks the outer derivative costs at most a constant times $B_*^{p(N+1)}$ by \eqref{smooth}. Since $p\le j$, their product is bounded as in \eqref{bound} with $H_*=B_*R_0$. The composed cutoffs obey the same bound without the $B_*$ factor. The product rule distributes exactly $j$ differentiations among the four factors, and undifferentiated factors are bounded by their ranges.
\end{proof}

\paragraph{Choosing one gain for each order.}
Fix $K=4J+100$ and then $L_*>2$ so large that
\begin{equation}\label{gain}
 L_*>2H_*^{J+1},\qquad L_*^{-10}<\tau,\qquad
 L_*^K>\max\{2,\|D_x f_s\|,\|(D_x f_s)^{-1}\|\}
\end{equation}
uniformly in $s,x$ and the two models, in fixed smooth metrics. The final norm is for the inverse linear map at the image point. For the prescribed integer $r\ge1$ take
\[
 L=L_*^r,\qquad Q=H_*^{r(J+1)},\qquad q_0=Q/L<2^{-r}.
\]
At fixed $m$ there are at most $J(m+1)$ indices $n$ and $n+m+1\le(J+1)(m+1)$. Summing the $C^r$ norms in this row costs at most
\[
 C'_r J(m+1)L^{1-m}Q^{m+1}
     = C'_r JQ^2(m+1)q_0^{m-1}.
\]
After row $M$ the tail is bounded by $C'_r JQ^2(2M+6)2^{-M}$ by summing at ratio $1/2$. This controls derivatives through order $r$ even when the backward length tends to infinity, since then $m$ tends to infinity too. Each finite partial sum is smooth on the whole ambient domain. Uniform convergence through order $r$ gives a $C^r$ input, including at histories which never reach a test. The preparation cutoff makes the sum zero near the period seam. The tail estimate concerns the input, with no uniform bound required on derivatives of long iterates of the final diffeomorphism.

\subsection{One step}

Use a closed unit ball of dimension $b$ for each register $v_\ell$. Use a smooth radial embedding $S$ of $\mathbb R^b$ into the ball of radius $1/2$ which is identity for $r\le1/4$. Explicitly, for $u=(r-1/4)_+$ choose a smooth $0\le\vartheta\le1$ equal to zero up to $1/32$ and one from $1/16$ onwards. Define the radius by $p(0)=0$, $p'(r)=(1+256u^2\vartheta(u))^{-1}$. The integral beyond $1/4$ is at most $1/16+\pi/32<1/4$. The eigenvalues of $DS$ are $p'(r)$ and $p(r)/r$, both 1 at zero. The second is the average of the first over $[0,r]$. Both lie in $[\sigma,M_S]$ on $[0,L]$, where $\sigma=(1+256L^2)^{-1}>0$ and $M_S=1$.

Take a smooth periodic scalar $\mathfrak a(t)$ between $L^{-K}$ and $L$, equal to $L^{-K}$ on $[0,73]$ and $L$ on $[75,175]$, with smooth transitions elsewhere and constant near the period seam. Use the following step on
\[
    \mathcal X=(\mathbb R/200\mathbb Z)\times W^8\times (D^b)^8.
\]
Write $v=(v_\ell)_\ell$. At time $t$ in the read window, first replace $x_\ell$ by $D_{\gamma_k(t)v_\ell}(x_\ell)$, with the multiplier periodically extended. Elsewhere this operation is identity. Write $\widetilde X$ for the resulting positions and update the registers by
\begin{equation}\label{register}
 v'_\ell=S(\mathfrak a(t)v_\ell)+U_\ell(t,\widetilde X).
\end{equation}
Finally apply \eqref{eq:6.1} to $(t,\widetilde X)$, leaving the updated registers unchanged. The input at a read is zero, so \eqref{register} uses the same value before or after the position operation. Denote the composition by $E_P$.

\paragraph{Injectivity and differential bounds.} We check that $E_P$ is an orientation-preserving $C^r$ embedding into the interior. At fixed $(t,v)$ the read consists of diffeomorphisms. At fixed $(t,\widetilde X)$ the register step is injective with singular values in $[L^{-K}\sigma,L M_S]$ in its diagonal block, and output norm in each register strictly below $17/32$. The two parts of \eqref{eq:6.1} preserve orientation by the clock bound and the choice of signs in Section~3. Equip $\mathcal X$ with the product of the clock metric, fixed smooth metrics on the positions and Euclidean metrics on the registers. In this product metric we have
\begin{equation}\label{jacobian}
 |\det DE_P|\ge\tfrac12 c_R^{64}(L^{-K}\sigma)^{8b}c_f^{64}>0,
\end{equation}
where $c_R,c_f$ are the positive minima of the smallest singular values of the position read maps and the $f_s$, respectively, on the indicated compact parameter sets. The read minimum is taken over $|v|\le1$ in a single channel and the position minimum over $s\in[0,1]$. Off-diagonal terms do not enter these triangular determinants.

Recover the positions and clock with $G_-$, then recover each register by
\[
 v_\ell=\mathfrak a(t)^{-1}S^{-1}\big(v'_\ell-U_\ell(t,\widetilde X)\big).
\]
Undo the reads using these registers. This is a $C^r$ inverse on the image. Section~9 constructs a global inverse.

\subsection{The register estimate}

Fix any complete passage. Use early, preparation and read plateaus hit by the clock, choosing one triple $\ell=(i,j,k)$, and let their sample indices be $u,p,v_0$. Thus $n=p-u$ and $m=v_0-p$. All positions at $u$ belong to $U$. The past at $p$ recovers $u$ exactly. In the unforced prediction the clock up to $v_0$ is the actual one, since all earlier reads lie where speed is one. The selected position also agrees through the instant just before its read because its own read support cannot have been hit earlier. The other positions cannot affect it there. The index pair is included by Lemma~\ref{lem:comparison}. The three cutoff values equal one, so \eqref{prediction} gives this channel precisely
\[
              L^{1-m}B_{n+m}(x_{\ell,u},x_{\ell,v_0}).
\]
Before $p$ this channel has had no input in the passage. After $p$ it receives no other input up to $v_0$.

Of the $n$ updates from $u$ to $p$ at most 16 have clock greater than 73, and at least 50 have clock at most 73. Indeed the increments in the final unit-speed stretch are one and all increments are at most one. Write $a_0$ for the number at most 73. Starting at norm at most one, the contribution of old data at the read, in the calculation with $S$ replaced by the identity, is bounded by
\begin{equation}\label{olddata}
 L^{-Ka_0+16+m}\le L^{-Ka_0+16+J(a_0+17)}\le L^{-10},
\end{equation}
using $n\le a_0+16$ and $a_0\ge50$. The middle exponent is $-(3a_0-17)J-100a_0+16\le-270984$. By \eqref{gain}, $L^{-10}<\tau$. The first $a_0$ gains are contractions and the remaining at most 16 before preparation are bounded above by $L$. Count the gain on the old data at preparation and the $m-1$ further gains up to the read. The new term is added after the preparation gain, so its net multiplier at the read is $L^{1-m}L^{m-1}=1$. All $m$ of these gains equal $L$. The linear trajectory therefore stays in the identity region of $S$ at every application. Explicitly the contracted old data at each multiplication up to the last contraction are at most $L^{-K}$, and afterwards bounded by the left side of \eqref{olddata} using the remaining worst-case gains. The input at $p+1$ grows by at most $L^{m-1}$ and contributes at most $1/128$ at any of those times. Their sum is at most $L^{-10}+1/128<1/4$. Induction verifies the linear calculation before it is used.

At the read plateau the pair $(x_{\ell,u},x_{\ell,v_0})$ is admissible at length $N=n+m$ because the selected position has followed the unforced steps up to that instant. At this pair the two errors satisfy
\[
 |v_\ell-B_N|\le L^{-10}<\tau,\qquad
 |v_\ell-a_N|\le |v_\ell-B_N|+|B_N-a_N|<2\tau.
\]
 By Lemma~\ref{lem:motion} the read sends its position to $|z|<r_1/2$. There are no further reads of this channel in the passage. All subsequent position steps through the next first wait use $f_0$. Thus this coordinate forces the clock to stay below or at the next 50 once it enters that wait. In particular no lifted orbit is unbounded. Otherwise it would have a complete passage, contradicting this conclusion. This argument imposes no condition on any of the initial registers or on what the seven other reads did.

\section{Entropy on a trapping block}

Let $\Delta$ be the nonnegative one-step displacement of the lifted clock. From any starting time the displacement over any number of iterates is at most $450$. Indeed, the next period boundary is within $200$. If a complete passage follows it, the clock cannot pass the next first waiting point, an additional $200+50$ from that boundary. Failure to reach either boundary only shortens this bound. Thus for every invariant probability $\mu$,
\[
 0\le N\int\Delta\,d\mu
 =\int\sum_{j=0}^{N-1}\Delta\circ E_P^j\,d\mu\le450 .
\]
It follows by invariance and a countable intersection that almost every trajectory has zero displacement at every step. Its clock is fixed at $50$ or $130$, since the speed is positive elsewhere.

At $50$ the positions follow $f_0$. At least one position lies in $|z|\le r_1$ and hence converges to its center $p_i$. Recurrence forces that position to be $p_i$ already. At $130$ the positions follow $f_1$, and the vanishing of $e_2$ requires at least one position to equal a center. In either case the input vanishes and the read operation is the identity. Each register evolves by a fixed increasing radial function with constant direction. Every recurrent register is fixed, so these maps have entropy zero by the variational principle.

There are $2\cdot8\cdot2=32$ closed product sets obtained by fixing the clock at a waiting point and one position at a specified center. Each is forward invariant since that center stays fixed. Their union has full measure for every invariant probability by recurrence. For any one of these sets $C$ we have $C\subset E_P^{-1}C$ and $\mu(E_P^{-1}C)=\mu(C)$, so $C$ is invariant modulo $\mu$. Every ergodic probability gives full measure to at least one such set. The restriction there is a direct product with seven free positions. Taking products of spanning sets and applying Lemma~\ref{lem:one} and the variational principle gives the upper bound $7\log\lambda$.

Conversely, fix the clock at $50$, one position at a center and all registers at zero. The remaining seven positions follow independent copies of $f_0$. Products of the separated sets in Section~4 give $\mathcal N_{n}^7$ separated points at a common scale. Thus
\begin{equation}\label{eq:8.1}
 \htop(E_P)=7\log\lambda.
\end{equation}

\section{The closed manifold and the global inverse}

Two independent embeddings with reciprocal matrices do not automatically have compatible boundary maps. We prove compatibility after disk stabilization. All rounding is done inside the original block, with the full images of the relevant embeddings left inside.

\subsection{A reference diffeomorphism and a stabilization argument}

There exists an orientation preserving smooth diffeomorphism $H$ of $W$ acting by $A$. For a direct deduction take the embedding $f_0$ with $P=A$. It is a homotopy equivalence by simple connectivity and its integral homology isomorphism. Take $W^\prime=f_0(W)$, $S=\partial W^\prime$ and $C=W\setminus\operatorname{int}W^\prime$. Each component of $C$ meets $S$ by connectedness of $W$. The exterior collar of the connected $S$ meets only one component, so $C$ is connected. Van Kampen applied to the union along the inner boundary gives $\pi_1 C=0$. Excision gives $H_*(C,S;\Z)\simeq H_*(W,W^\prime;\Z)=0$. Poincaré–Lefschetz duality and the integral universal coefficient theorem give the same at the outer boundary. Both boundary components are simply connected, so the two inclusions are homotopy equivalences. The smooth simply connected $h$-cobordism theorem \cite{Milnor} applies in dimension eight.

Parametrize the product collar from the inner boundary using $f_0$ there. By collar uniqueness one may match the collar coming from the inner piece. Stretch a domain collar through this product, leaving $f_0$ unchanged off a slightly larger collar, to obtain $H$. This does not change its homotopy class. Use collars so $H$ has product form $(u,r)\mapsto(h(u),r)$ near $\partial W$ for a fixed common collar on source and target. This last adjustment is uniqueness of collars applied to the transported collar, by an isotopy fixed on the boundary. It works also for $H^{-1}$.

\paragraph{Stabilization.}
For a disk of dimension $b\ge24$, the stabilized embedding
\[
             (x,v)\mapsto(f_0 x,\nu v),\qquad 0<\nu<1,
\]
is isotopic through oriented embeddings of $W\times D^b$ into its interior to the product of a small inward collar push composed with $H$ and a disk shrink, for $P=A$. For $P=A^{-1}$ use $H^{-1}$ instead. The following proof also allows any short positive-time radial disk flow equal to the identity deep inside the disk and strictly inward at its boundary as the final disk shrink. A linear shrink is isotopic to that flow by interpolation of the strictly increasing radius functions.

Indeed the restrictions to $v=0$ are homotopic in the interior. Maps of $W$ to $W$ are classified here by the two images of the sphere generators, since $W\simeq S^2\vee S^2$, $\pi_1 W=0$ and $\pi_2W=H_2W$. Smooth the homotopy relative to stationary ends. Relative general position makes it a path of embeddings of $W$ in $\operatorname{int}(W\times D^b)$. The coincidence equation at a common parameter has domain dimension $2\cdot8+1$ off the diagonal and codimension $8+b$. Failure of injectivity of the derivative in the $W$ directions has codimension $b+1$ on a domain of dimension 9. Both bad sets are avoided by transversality since $17<8+b$ and $9<b+1$. These counts apply on boundary strata as well, using extensions to a collar and transversality there. Equivalently one perturbs the two values at distinct source points independently and the first jet at one point arbitrarily, then exhausts the off-diagonal by compact sets.

Transport a positive normal frame along this isotopy from the vertical frame at the first end, using a bundle connection for a product metric with Euclidean disk factor. At the other end it differs from the chosen positive vertical frame by a map $W\to\mathrm{GL}^+(b)$. Every such map is nullhomotopic because $W$ is a bouquet up to homotopy, the group is connected, and $\pi_2 \mathrm{SO}(b)=0$ (start at $\mathrm{SO}(3)$ covered by $S^3$ and use the sphere fibrations). Adjust the transport by a smooth homotopy to match the other end. Exponentiating a sufficiently small uniform disk in those frames gives embeddings for every parameter. Compactness, local invertibility and separation of distinct core points give a common thickness exactly as in Section~3. At the ends this is ordinary small linear disk scaling in the product metric. Shrink to that size before the isotopy and enlarge after it. This explains why merely comparing matrices without stabilization would be insufficient.

\subsection{Isotopy on the whole block}

Let $E^0_{P,L}$ denote the smooth embedding obtained by setting all $U_\ell$ to zero and retaining the reads. We first deform this embedding through smooth embeddings into the interior. Turn off the read arguments by scaling them to zero. Deform the positive gain to 1 and then interpolate the radial profile on the unit ball to a linear shrink of ratio $1/4$. The radial derivative and the tangential multiplier stay positive. Next scale $s$ to zero and then the clock increment to zero. The triangular order preserves injectivity and nonsingularity at every stage. We arrive at the smooth product
\begin{equation}\label{simple}
 (t,X,v)\longmapsto(t,f_0^{\times8}(X),v/4).
\end{equation}
Apply the stabilization of Section~9.1 in each factor. Use stationary reparametrizations at the ends of all paths so that the concatenation is smooth.

On the product let $\mathcal H$ act by $H$ on each position and identity elsewhere. Choose a vector field $V$ equal to the sum of the inward collar fields in each factor, with smooth cutoffs to zero inside. Use a common sufficiently small collar on which $\mathcal H$ is product, so $V$ commutes with $\mathcal H$. On disk factors use radial collars. Let $P_\epsilon$ denote its flow for a fixed short time $\epsilon>0$. The preceding isotopies can thus end at $P_\epsilon\mathcal H$ and $P_\epsilon\mathcal H^{-1}$ respectively.

For each sign take a smooth cutoff $\chi_P$ compactly supported in $\operatorname{int}\mathcal X$, equal to one on
\begin{equation}\label{compact}
 \mathcal K_P=(\R/200\Z)\times f_0(W)^8\times
       \{v: |v_\ell|\le17/32\text{ for every }\ell\}.
\end{equation}
Through stage \eqref{simple} every image stays in $\mathcal K_P$, since $f_s(W)=f_0(W)$ and the radial outputs stay below $1/2$. The remaining paths can be fixed independently of $L$ and have compact union of images in the interior. Thus a single compact subset of the interior contains both supports and all images for every $L\ge2$. This uniform containment allows us to fix the manifold before prescribing $r$.

Choose a smooth rounding $X_0$ of the product inside $\mathcal X$ after these isotopies are fixed. For each boundary coordinate $r_i$ increasing inward take a smooth function $\varphi$ equal to zero for $r_i\ge\eta$, strictly decreasing where positive, with $\varphi(0)=2$. For example, use $\varphi(r)=2\exp(-r/(\eta-r))$ for $0\le r<\eta$, extended by zero. Use the region $\sum_i\varphi(r_i)\le1$, extending each term by zero outside its collar. Choose $\eta$ small enough for $V$ to point strictly inwards on the new boundary and for the fixed compact set containing the images and cutoff supports to lie in its interior. The regular value condition follows from the strict negative derivative chosen where positive. This domain is preserved by $\mathcal H$. Its inclusion in the product is a homotopy equivalence by flowing inward, since the short push sends the entire product inside and preserves the rounded region during the push. These homotopies commute with $\mathcal H$.

Form the oriented double $M$ of $X_0$, labeling the two halves $+$ and $-$. In the collar given by the flow of $V$ make signed time positive on the $+$ side. The field equal to $V$ on $+$ and $-V$ on $-$ is smooth across the seam, since it is just the signed time vector field there. The double $F_{\rm ref}$ of $\mathcal H$ is smooth in these coordinates and commutes with the flow. Define $F_0$ to be that double followed by the time $\epsilon$ flow. It is a smooth orientation preserving diffeomorphism and
\[
 F_0|_+=P_\epsilon\mathcal H,\qquad F_0^{-1}|_-=P_\epsilon\mathcal H^{-1}
\]
in the coordinates of the respective copies. Both images are strictly interior. In signed coordinates $(y,\xi)$ the doubled reference is $(y,\xi)\mapsto(\mathcal H_\partial y,\xi)$, where $\mathcal H_\partial$ denotes the boundary restriction. The homotopy equivalence above gives connectedness of $X_0$, and its boundary is nonempty. Consequently the double is closed, smooth, connected and oriented, of dimension $1+8\cdot8+8b=65+8b$.

\subsection{Extending the smooth isotopies}

For each sign run the preceding path on $X_0$ from the corresponding restriction of $F_0$ or $F_0^{-1}$ to $E^0_{P,L}|_{X_0}$. For a path $a_\theta$ of these embeddings, prescribe velocity $\partial_\theta a_\theta(x)$ at $(\theta,a_\theta(x))$. The trace $(\theta,x)\mapsto(\theta,a_\theta(x))$ is an embedding by compactness, injectivity and the nonsingular diagonal blocks $1,Da_\theta$. Its inverse is smooth up to the boundary. Extend the scalar components of the velocity in smooth ambient frames on collars of this trace, using a partition of unity. The stationary ends allow extension in time. Cut off away from the seam, retaining the prescribed values on the compact trace. Uniqueness for the resulting time-dependent flow realizes the given path by postcomposition.

Denote these ambient time-one maps by $\Phi_\pm$, extended by the identity outside the corresponding half. They are smoothly isotopic to the identity. With $X_\pm$ the two closed copies of $X_0$, the smooth diffeomorphism $G_L=\Phi_+F_0\Phi_-^{-1}$ satisfies
\[
 G_L|_{X_+}=E^0_{A,L}|_{X_0},\qquad
 G_L^{-1}|_{X_-}=E^0_{A^{-1},L}|_{X_0}.
\]

\subsection{Inserting the inputs on the target}

For target clock and positions $y=(t',X')$, put
\[
 (t_-,Z_-)=G_-(y),\qquad u_P(y)=\big(U_\ell(t_-,Z_-)\big)_\ell .
\]
This is a $C^r$ vector on the periodic base. At an output of $E^0_{P,L}$ one backward step recovers precisely $(t,\widetilde X)$, the old clock and positions \emph{after} the read. These are exactly the arguments in \eqref{register}, even during partial reads.

On the corresponding half keep $y$ fixed and use the vertical flow
\[
                  \dot v=\chi_P(y,v)u_P(y).
\]
Extend its field by zero. For a constant vector in place of $u_P(y)$ the solution is smooth in time, initial data and that vector. Substituting $u_P(y)$ at the fixed base gives a $C^r$ time-one map $\Psi_\pm$ with $C^r$ inverse given by time minus one. At the output of $E^0_{P,L}$ the straight segment adding $u_P(y)$ stays in \eqref{compact}, since $1/2+1/128<17/32$ in each register. The cutoff is one throughout this segment, so $\Psi_\pm E^0_{P,L}=E_P$ on $X_0$. In the transition region it is the reversed flow that gives the inverse.

Define on the whole double
\begin{equation}\label{global}
 F_r=\Psi_+G_L\Psi_-^{-1},\qquad F_r^{-1}=\Psi_-G_L^{-1}\Psi_+^{-1}.
\end{equation}
These formulas compose to the identity in both orders. The rightmost correction in each formula fixes the required source half pointwise. Hence
\begin{equation}\label{halves}
 F_r|_{X_+}=E_A|_{X_0},\qquad F_r^{-1}|_{X_-}=E_{A^{-1}}|_{X_0}.
\end{equation}
A correction may act at the \emph{image} of a seam point. On a two-sided neighborhood of the seam the forward germ is $\Psi_+G_L$ and the inverse germ is $\Psi_-G_L^{-1}$. Thus in the common signed coordinate the one-sided derivatives of every order through $r$, including mixed derivatives, agree as derivatives of one ambient map. The global formulas \eqref{global} also hold across the boundaries of the block images. The flows give isotopies through $C^r$ diffeomorphisms to the same smooth $F_{\rm ref}$ for all $r$.

\section{Entropy and integral homology on the double}

\subsection{Ergodic measures on the double}

Write $F=F_r$. No seam point is recurrent. Its forward orbit after one step stays in $F(X_+)$, a compact subset of $\operatorname{int}X_+$. Thus the seam has measure zero for every invariant probability. Since $X_+\subset F^{-1}X_+$, equality of their measures gives invariance modulo that probability. An ergodic probability therefore gives full measure to one half. On $X_+$ use \eqref{halves} and \eqref{eq:8.1} for $F$. On $X_-$ apply the same estimate to $F^{-1}$, since the metric entropies of an invertible measure-preserving transformation and its inverse agree by translating the joined partitions. The variational principle gives
\[
                              \htop(F)\le 7\log\lambda .
\]

For equality, $E_A(\mathcal X)\subset\mathcal K_A\subset\operatorname{int}X_0$. The embedding $E_A$ conjugates the map on $\mathcal X$ to its restriction to this compact forward-invariant image. Thus \eqref{eq:8.1} gives the matching lower bound on $X_+$.

\subsection{The integral action}

All corrections and the reference flow are isotopic to the identity. Consequently $F$ has the same action on homology as $F_{\rm ref}$. In forward time the reference product acts by $H$ in the positions on \emph{both} halves. Put $B_k=H_k(X_0;\Z)$ and $T_j=A^{\otimes j}$, with $T_0=(1)$. The equivariant collar push of Section~9.2 and the integral Künneth formula show that the $B_k$ are free. Choosing $j$ of the eight degree-two factors and either degree of the clock gives the following table. Each entry applies separately to each indicated degree.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$j$ & Degrees $k$ & Copies of $T_j$ in $B_k$ & Rank of $B_k$\\
\midrule
0 & 0, 1   & 1  & 1\\
1 & 2, 3   & 8  & 16\\
2 & 4, 5   & 28 & 112\\
3 & 6, 7   & 56 & 448\\
4 & 8, 9   & 70 & 1120\\
5 & 10, 11 & 56 & 1792\\
6 & 12, 13 & 28 & 1792\\
7 & 14, 15 & 8  & 1024\\
8 & 16, 17 & 1  & 256\\
\bottomrule
\end{tabular}
\end{center}

Folding the two halves onto $X_+$ retracts the inclusion and commutes with $F_{\rm ref}$. The pair sequence therefore splits equivariantly in each degree. Collapsing $X_+$ identifies the relative group with the relative homology of the opposite half. Thus, as integral modules with automorphism,
\[
\begin{aligned}
 H_k(M;\Z)&\simeq B_k\oplus H_k(X_0,\partial X_0;\Z)\\
          &\simeq B_k\oplus \operatorname{Hom}(B_{d-k},\Z).
\end{aligned}
\]
For the last isomorphism use Poincaré--Lefschetz duality and the universal coefficient theorem, whose Ext term vanishes. The action on the second summand is inverse transpose. Indeed, for the reference map $h=\mathcal H|_{X_0}$, naturality of cap product and preservation of the relative fundamental class give
\[
 h_*(\alpha\frown[X_0,\partial X_0])
 =((h^{-1})^*\alpha)\frown[X_0,\partial X_0].
\]
The only possible degrees are $0$ through $17$ and $d-17$ through $d$. Since $d\ge257$, the second range contributes nothing in degree $16$. In particular the inclusion of the positive half induces an isomorphism in that degree. Its action is exactly one copy of $T_8$.

The eigenvalues of $A$ are $\lambda$ and $\lambda^{-1}$. For $0\le i\le j$ the eigenvalue $\lambda^{j-2i}$ occurs in $T_j$ with multiplicity $\binom ji$, and the inverse transpose has the same multiset. The total rank is $4\cdot 3^8=26244$. The largest eigenvalue is $\lambda^8=987\lambda-377$, the larger root of $x^2-2207x+1$. We conclude that
\[
 \htop(F)= 7\log\lambda<8\log\lambda
       =\log\rho(F_{*,16})=\log\rho(F_*).
\]

\section{Derivative growth and the smooth minimum}

\subsection{The growth of the constructed maps}

The transient part of an orbit can have very large derivatives. To find the asymptotic rate it suffices to bound one-step norms on full orbits of invariant measures. Choose a smooth metric agreeing with the respective product metrics on neighborhoods of the two disjoint compact sets $\mathcal K_P$ in \eqref{compact}. For any invariant probability almost every full orbit stays in one of these sets with a stalled clock. Indeed, each half is invariant modulo that measure and maps into the corresponding compact set in its trapping direction. Apply invariance and intersect over all integer translates of the full-measure conditions from Sections~8 and~10.

At a stall the full derivative of the trapping map is block diagonal. The active $b_i$ has derivative zero at its maximum and $De_i=0$ at a zero of the nonnegative test in the interior. The functions $s$ and $\mathfrak a$ are locally constant and the inputs and reads are inactive on neighborhoods. The clock entry is 1. The norms of each position block and its inverse are bounded by $L^K$ by \eqref{gain}. At $50$ the register derivative is $L^{-K}I$. At $130$ its singular values are between $L/(1+256L^2)$ and $L$, and
\[
 (1+256L^2)/L\le257L\le L^{10}\le L^K.
\]
We thus have the same bound $L^K$ for both time directions along these full orbits, taking inverse derivatives at the corresponding image points.

For $f=F_r$ or $F_r^{-1}$ choose $x_n$ maximizing $\|D_xf^n\|$ and pass to a weakly convergent subsequence of $\nu_n=n^{-1}\sum_{i=0}^{n-1}\delta_{f^i x_n}$. Its limit $\nu$ is invariant since the endpoint terms in $f_*\nu_n-\nu_n$ have total variation at most $2/n$. By the chain rule,
\[
 \frac1n\log\|D_{x_n}f^n\|\le\int\log\|Df\|\,d\nu_n.
\]
Continuity of the integrand gives $R(f)\le K\log L$. In each trapping model the point with clock $50$, all positions at centers and all registers zero is fixed and belongs to its own image. The inverse of the trapping map expands a register there by exactly $L^K$. The negative half gives a lower bound for $F_r$, the positive half for $F_r^{-1}$. Consequently
\[
 R(F_r)=R(F_r^{-1})=K\log L=cr,\qquad c=K\log L_* .
\]

\subsection{The volume estimate and its consequences}

For a $C^s$ diffeomorphism $f$ of a closed smooth manifold, $s\ge1$ integral, we use
\begin{equation}\label{volume}
 \log\rho(f_{*,k})\le\htop(f)+\frac{k}{s}R(f)
 \qquad\big(\rho(f_{*,k})>0\big).
\end{equation}
Indeed, Yomdin's volume theorem \cite{Yomdin}, in the formulation of Potrie \cite[Definition~7.1 and Theorem~7.3]{Potrie}, bounds the upper exponential growth of the parametrized volume of $f^n\circ\sigma$ for each smooth $k$-cube $\sigma$ by the right side. For $s=1$ the elementary bound $kR(f)$ suffices. Degree zero is immediate.

For the passage to homology, represent a real homology basis by finite cycles in a smooth triangulation and choose dual smooth closed forms. The entries of $(f^n)_{*,k}$ are integrals of these forms over the images of the cycles. Their absolute values are bounded by a fixed constant times a finite sum of parametrized volumes, counted with multiplicity. To use cubes on simplices, the map
\[
 (t_1,\ldots,t_k)\longmapsto
 \left(t_j\prod_{i<j}(1-t_i)\right)_{j=1}^k
\]
onto the standard simplex is one-to-one on the interior with Jacobian $\prod_{i<k}(1-t_i)^{k-i}$, and the boundary has measure zero. The finite sum costs no additional exponential rate. The spectral radius formula now gives \eqref{volume}.

For a $C^s$ representative of our class with entropy at most $7\log\lambda$, apply \eqref{volume} in degree $16$ to both time directions. Their entropies agree and their degree-$16$ spectral radii both equal $\lambda^8$. Thus
\[
 \min\{R(f),R(f^{-1})\}\ge \frac{s}{16}\log\lambda .
\]
The linear order in the differentiability is therefore necessary. We do not optimize the constant. For fixed $r$ the estimate excludes $F_r\in C^s$ when $s>16cr/\log\lambda$. It does not decide membership in $C^{r+1}$.

For smooth representatives let $s$ tend to infinity to obtain $\htop(f)\ge8\log\lambda$. To attain this bound stop the embedding paths at \eqref{simple} and use the smooth extension in Section~9 on the same double for the two signs. Each product has entropy $8\log\lambda$ by Lemma~\ref{lem:one}, using products of spanning sets and the $\mathcal N_{n}^8$ separated points. The clock is stationary and the registers contract. As in Section~10 the image conjugacy preserves the lower bound after rounding, and every ergodic measure lives on one half. The resulting smooth diffeomorphism is smoothly isotopic to $F_{\rm ref}$ and attains the bound. This proves Theorem~\ref{thm:main}. \hfill$\square$

\section{Representatives of exact regularity}

The convergence estimate of Section~7 is sufficient for $C^r$ regularity. To prescribe an exact class we can introduce a local singularity whose regularity is easy to read from the map.

Fix $k\ge1$ and take $f=F_{k+1}$. Choose a coordinate ball $B$ about a nonfixed point with $f(B)\cap B=\varnothing$. In coordinates centered there let
\[
 T(x)=x+\epsilon\zeta(x)\,u(x_1)e_2,
\]
where $e_2$ is the second coordinate vector and the smooth cutoff $\zeta$ is supported compactly in $B$ and equals one near zero. Extend by the identity. For each of the germs below we take the ball small enough for the formula to be defined. For sufficiently small $\epsilon>0$ this is strictly increasing with positive derivative on each line in the second coordinate and equals the identity outside a compact interval on that line. It maps $B$ onto itself, and scaling $\epsilon$ to zero gives an isotopy. Local inversion gives the same regularity for its inverse.

\begin{itemize}
\item For $0<\alpha<1$ take $u(t)=|t|^{k+\alpha}$. Its $k$th derivative is $\alpha$-H\"older, and on the positive ray it is a nonzero multiple of $t^\alpha$. No larger exponent up to one is possible.
\item For a Lipschitz $k$th derivative without $C^{k+1}$ take $u(t)=(t_+)^{k+1}$. The next one-sided derivatives at zero differ.
\item For $C^k$ without any positive H\"older exponent at order $k$, let $u$ be a $k$-fold primitive of the continuous germ $1/\log(e/|t|)$, assigned value zero at $t=0$. The germ tends to zero more slowly than every positive power of $|t|$.
\end{itemize}

The conjugate $\widetilde f=TfT^{-1}$ equals $fT^{-1}$ on $B$. Any of the excluded improvements in regularity there would transfer to $T^{-1}$ by composition with $f^{-1}$, and hence to $T$ by inversion. Thus $\widetilde f$ and its inverse have exactly the stated regularity. The isotopy, entropy and homological action persist. Conjugation changes the supremum derivative norm of any iterate by at most a factor $\|DT\|_\infty\|DT^{-1}\|_\infty$ in either direction, so both growth rates are $c(k+1)$ with this choice of $f$.

For the integer example one can even retain the rate $ck$. Start with $F_k$ and choose $B$ in the positive interior near the fixed point at clock $50$ from Section~11. Take as its center a nearby point with a small nonzero register, so it moves under the contraction. The map is smooth throughout this neighborhood by \eqref{halves}, since the input vanishes there. Its local inverse is smooth on the image. This is all the local regularity needed in the preceding argument with the logarithmic germ. Globally the resulting map and inverse are $C^k$, and the same conjugacy estimate gives the claimed rate.

\subsection*{Scope of the computations}

The companion program checks finite identities using integer and rational arithmetic. It forms the degree-$16$ inverse product, compares characteristic polynomials from power traces with the reciprocal factors, enumerates signed words and tests all $18^3$ triples of phase cells. It checks sample delay and register exponents, compares labelled partitions with Taylor coefficients in polynomial and rational models through order eight, and tests the smoothing scales, series tails and recovery of inputs in triangular examples. These tests do not construct the manifold or evaluate the derivatives of its histories. The uniform estimates, invertibility, entropy and growth rates follow from the proofs above independently of the computations.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript preparation and editing.

\end{document}